\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,pdftitle={Sharp dyadic probes for binary biquadratic forms}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
{\small PAPER VI / REVIEW DRAFT 7 \hfill ARITHMETIC TENSOR GEOMETRY}

\vspace{5mm}
{\LARGE\bfseries Sharp dyadic probes for binary biquadratic forms\par}
\medskip
{\small\par\href{https://orcid.org/0009-0006-4942-2716}{\textbf{Ben Krueger}} --- Research direction, conceptual connections and curation.\par\textbf{AI disclosure.} OpenAI Codex developed the mathematical arguments, wrote the manuscript and produced the Lean proofs. Claude reviewed draft 1 and parts of draft 2.\par Independent specialist review pending.
Theorem~\ref{adaptive} is formalized in Lean. No priority claim.}

\textbf{Abstract.}
For a form of bidegree $(2,2)$ on two pairs of integer variables, how many
fixed evaluations determine the entire function of capped $2$-adic
valuations? We prove that the minimum is nine at cap two and 36 at cap
three. The latter lower bound uses a pair of forms separated on just one
projective residue cell. We count $19\,683$ profiles at cap two. A rank
calculation gives $2\,886\,742$ at cap three, checked separately by
enumerating all $8^9$ coefficient arrays. Thus 36 fixed questions can
yield a record requiring only 22 bits. For adaptive queries we prove a
sharp worst-case bound of $8H-7$ for every cap $H\ge2$. A common
subgroup adversary and a family with four arrays per profile give the
lower bound. Lean verifies the adaptive optimum over the integers. At cap three the minimum drops from 36 to 17. Fixed lists
require at least $36\cdot 2^{H-3}$ calls at every cap $H\ge3$.
We obtain the exact fixed minimum 108 at cap four. Over any prime,
smooth zeros with independent evaluation rows give a sharp cost
for learning coefficient directions in a known residue class.

\section{Which information is being reconstructed?}
Write $m(x,t)=(x^2,t^2,xt)^{\top}$ and
\[
 Q(X,Y)=m(X)^{\top} C m(Y), \qquad C\in M_3(\Z).
\]
There is no evenness restriction on the mixed coefficients. A profile is
the function on $\Z^2\times\Z^2$ given by
$c_H(Q(X,Y))$, where $c_H(a)=\min(H,v_2(a))$ and $c_H(0)=H$.
A fixed separating set is chosen before any answers are seen. Agreement
there must imply agreement everywhere, including at inputs with even
content. We allow only evaluations of the given form. Arbitrary
interventions on its coefficients would define a different problem.

Projective $P$-orderings provide a framework for homogeneous
integer-valued polynomial interpolation \cite{jp}. Valuation trees describe
the valuation of individual two-variable quadratics \cite{trees}. Here
the data are truncated valuations and the unknown is an entire equivalence
class of four-variable forms. Our question compares all such forms using
one common set of measurements.

\begin{theorem}\label{main}
For $H\ge2$ there exists a separating set of size at most $9\cdot4^{H-2}$.
Equality for the minimum holds at $H=2,3$. Every fixed separating
set at cap three must meet each of the 36 primitive projective cells
modulo four.
\end{theorem}

\subsection*{The upper bound}
Write $L=2^{H-1}$. In each slot take
\[
 E_L=\{(1,j):0\le j<L\}\ \cup\ \{(2j,1):0\le j<L/2\}.
\]
A primitive vector (one odd entry) is an odd multiple of a unique such
representative modulo $L$, by inversion of an odd coordinate. Odd scaling
preserves every reading. The product grid contains
$E_2^2$ with $E_2=\{(1,0),(1,1),(0,1)\}$.

In the order $(1,0),(0,1),(1,1)$ the cardinal polynomials are
\[
 d(X)=(x^2-xt,t^2-xt,xt)^{\top}.
\]
Indeed a quadratic $ax^2+bt^2+cxt$ has values $a,b,a+b+c$.
Hence for the matrix $V$ of nine actual values we have
$Q(X,Y)=d(X)^{\top}Vd(Y)$. This identity holds integrally.
Equal readings on the product grid imply equal parities on the nine
points, hence $Q'-Q=2R$ with integral coefficients.

Lift any odd multiples of representatives by multiples of $L$.
Each evaluation changes by a multiple of $L$ and the two increments agree
modulo $2L$, by applying the lift to $2R$. Equal costs below $H-1$
remain unchanged. At costs $H-1$ and $H$ the reading determines the
residue modulo $2L$ exactly, so equality persists. Finally factoring
$2^a,2^b$ out of nonzero input vectors adds $2a+2b$ to each valuation
before capping. A zero vector gives cost $H$. This proves the upper
bound. Individual readings can change on lifting. The conclusion
concerns agreement of two profiles.

\section{Two sharp lower bounds}
At cap two every assignment of the nine costs occurs. Choose actual
values $1,2,0$ for costs $0,1,2$ respectively and interpolate with $d$.
Thus there are exactly $3^9$ profiles and fewer than nine ternary
questions cannot separate them, even adaptively.

At cap three compare $x^2y^2$ with $(x^2+2xt)y^2$. On $E_2^2$ their
costs agree. At $X=(2,1)$ and $Y=(1,0)$ their values are four and eight.
To show that \emph{every} cell of $E_4^2$ is necessary requires a more
localized example.

\begin{lemma}
The forms
\[
 Q=xt(y^2+yz)+(x^2+xt+t^2)z^2,\qquad Q'=Q+2x^2yz
\]
have different cap-three readings exactly for $x,y$ odd,
$t\equiv0\pmod4$, $z\equiv2\pmod4$.
\end{lemma}
\begin{proof}
For $x$ even or both $y,z$ even the perturbation vanishes modulo eight.
If $x,z$ are odd then $y(y+z)$ is even and $x^2+xt+t^2$ is odd,
so both outputs are odd. For $x,y$ odd and $z$ even, only $z=2\bmod4$
can matter. Then the perturbation is four modulo eight, which separates
exactly when $4\mid Q$. Modulo four we have $Q=xty(y+z)$ with the
factor multiplying $t$ odd.
\end{proof}

The lemma isolates one pair of projective classes modulo four and gives no
separation at nonprimitive pairs. In either slot swap coordinates if
needed to put an odd entry first. A shear adding an integral multiple of
the first coordinate to the second sends its slope to any prescribed
slope modulo four. These unimodular maps permute the classes and preserve
primitivity. Precomposing the two forms separately in each slot therefore
isolates any desired cell. A fixed test list missing that cell fails on
the transported pair. This completes Theorem~\ref{main}.

\section{Counting the possible records}
At cap two the same reasoning gives a geometric formula for arbitrary
positive slot dimensions $m,n$. Let $P$ range over all bidegree $(2,2)$
forms over $\F_2$. Let $r(P)$ be the rank of the monomial evaluation
matrix restricted to pairs of nonzero binary vectors where $P$ vanishes.
The profile count is
\[
                         \sum_P 2^{r(P)} .
\]
Indeed, evaluations on basis vectors and sums of two distinct basis
vectors recover each quadratic coefficient modulo two. Apply this in
both slots. For fixed parity $P$, add twice an arbitrary form to a
chosen lift. Only zeros of $P$ can see this change, and on them the
second bit changes by the evaluation matrix. Every image vector occurs.
The lift argument of Section 1 applies verbatim to primitive pairs of
these dimensions. In binary dimensions the nine evaluation rows form
a basis and every subset is independent, recovering $3^9$.

\begin{theorem}[Computer-assisted count]
At cap three there are $2\,886\,742$ binary biquadratic profiles.
The minimum fixed-length record has 22 bits, compared with 15 at cap two.
\end{theorem}
\begin{proof}
Let $M$ have 36 rows indexed by $E_4^2$, each the nine products
$d_i(X)d_j(Y)$ in a fixed order. For each cap-two table take the baseline
vector $v$ of nine values in $\{1,2,0\}$ as above. All possible actual
sample vectors modulo eight lifting this table have entries
\[
 v_i+\delta_i u_i,\qquad
 \delta_i=\begin{cases}2&v_i=1,\\4&v_i\ne1,\end{cases}
 \qquad u_i\in\Z .
\]
They are independent choices by integral interpolation. Each row of $M$
has exactly one odd entry since modulo two each cardinal polynomial
is one at its own point and zero at the other two. Retain only rows $j$
where $(Mv)_j$ is divisible by four. On every discarded row the cap-two
cost is fixed and less than two, hence also fixes the cap-three cost.
On a retained row the unique odd entry lies at an even sample, so
$M_{ji}\delta_i/4$ is integral for all $i$. Put
\[
 D_{ji}=(M_{ji}\delta_i/4)\bmod 2\quad\text{on retained rows}.
\]
The last bits of those rows vary by precisely the image of $D$ over
$\F_2$. Each such bit distinguishes the residues zero and four.
Distinct lower tables are disjoint because the nine points are among
the 36. The following histogram gives the number $n_r$ of lower tables
of rank $r$.
\[
\begin{array}{c|rrrrrrrrrr}
r&0&1&2&3&4&5&6&7&8&9\\\hline
n_r&50&18&90&327&1134&1908&4290&3969&7896&1
\end{array}
\]
Thus $\sum n_r=19\,683$ and $\sum 2^r n_r=2\,886\,742$.
Taking ceilings of binary logarithms gives the storage bounds.
\end{proof}

\section{Adaptive queries at every precision}

A deterministic strategy can choose each input pair from earlier answers.
Its cost is the maximum number of calls before the whole profile is
determined. Computation between calls is free. Write $D(H)$ for the
minimum such cost. Only queries of the original form are available.

\begin{theorem}\label{adaptive}
For binary biquadratic forms,
\[
 D(1)=9,\qquad D(H)=9+8(H-2)=8H-7\quad(H\ge2).
\]
In particular 17 adaptive questions suffice at cap three and 16 cannot
suffice. The number 17 measures calls, not bits in the resulting record.
\end{theorem}

\subsection*{A rule for counting questions}
Work in the nine independent sample coordinates $V$ from Section 1 over
$R=\Z/2^H\Z$. Every query is a linear functional $l$ of these coordinates.
An answer $j<H$ means $l(V)\equiv 2^j\bmod 2^{j+1}$, while $H$ means
$l(V)=0$ in $R$. Thus a nonempty set of solutions in a translate of a
subgroup is again a translate of a subgroup.

\begin{lemma}\label{half}
On a finite translate $a+K$ a query is constant in cost, or its largest
answer class has exactly half the points. In the latter case one can
choose that half by a rule depending only on $K$ and $l$.
\end{lemma}
\begin{proof}
Write $l(K)=2^dR$ with $0\le d\le H$. The image is a coset of this
ideal, with equal fibre sizes. If $l(a)$ lies outside the ideal then all
values have the same valuation below $d$. If $d=H$ the image is a
singleton. Otherwise, when $l(a)$ lies in the ideal, the image is the
whole ideal. Exactly half its elements have cost $d$ and the rest have
higher cost. Answering $d$ imposes a congruence whose homogeneous part
is $l(w)\equiv0\bmod 2^{d+1}$ on $K$.
\end{proof}

\subsection*{Upper bound}
Ask for the nine sample costs. At cap one these give nine independent
bits by interpolation, proving both bounds there. At larger caps remove
the common content $t$ given by their minimum. If $t=H$ stop. Otherwise
divide all sample values by $2^t$ and work at cap $h=H-t$. The sample
costs at this cap are already known. Answers for the divided form are
obtained by subtracting $t$ from the original answers. If $h=1$ stop.

Normalize one odd sample to one by common odd scaling, which preserves
the profile. Suppose there are $k$ odd samples. Each of the other $k-1$
has $2^{h-1}$ choices. Each even sample has at most $2^{h-2}$ choices,
since its cost fixes its residue modulo four. These constraints define
one translate. Moreover the high bit of every nonpivot odd sample is
invisible. Indeed at a primitive pair the evaluation row modulo two
selects just one sample. If it selects an odd one, the answer stays odd.
Otherwise the coefficients on all odd samples are even. Nonprimitive
inputs follow by extracting content.

While two profiles remain, ask any separating question, available on
the finite grid of Theorem~\ref{main}. Lemma~\ref{half} at cap $h$
at least halves the number of candidates each time, and every nonempty
leaf still contains all $2^{k-1}$ invisible variations. Thus the maximum
number of further calls is
\[
 (k-1)(h-1)+(9-k)(h-2)-(k-1)=8(h-2).
\]
A single pass through the grid suffices, skipping questions already
forced. Once forced, an answer stays forced.

\subsection*{A family with very small fibres}
Index the parity samples $(1,0),(0,1),(1,1)$ by $0,1,2$.
Mark three odd positions in the array, with the other six even. Use
all permutations of rows and columns and transposes of
\[
 \begin{pmatrix} A&B&0\\0&0&C\\0&0&0\end{pmatrix}.
\]
Here $A,B,C$ denote odd entries and a zero only specifies even parity.
Fix any one marked position to the exact value one. Each such family
is a translate of cardinality $2^{8(H-1)}$.

\begin{lemma}\label{fibres}
For $H\ge2$, each profile represented in this family occurs exactly
four times within it.
\end{lemma}
\begin{proof}
At a primitive parity point choose the local coordinate by keeping a
unit coordinate equal to one and varying the other. The vector $d$ of
cardinal polynomials has derivative $(1,1,1)$ modulo two in this
coordinate at each of the three points, by direct differentiation.
Thus at an even cell the two partial derivatives of the form modulo two
are the parities of the column and row sums. This description respects
all the permutations and the transpose above.

Each of the six even cells has at least one odd derivative. In fact the
row sums modulo two are $(0,1,0)$ and the column sums are $(1,1,1)$.
Consequently each cell has two roots modulo four in local coordinates
above its parity point. Adding twice a binary direction changes the value
modulo four by twice the derivative in that direction. The two roots
therefore differ by twice the unique nonzero tangent direction modulo
four. Each lifts to a root modulo $2^H$. At level $j\ge2$ add $2^j$
in an odd derivative direction if necessary to clear the next bit.
This preserves the earlier residues and the odd derivative.

For one form in the family choose one such lifted root in each even
cell and a second root from the other branch in cells $(0,2)$ and
$(1,0)$. Every form with the same profile must vanish there too. Form
the eight evaluation rows in sample coordinates and delete the fixed
pivot column. In the two remaining odd columns all entries are even.
Divide those columns by two over the integers. We claim that the
resulting square matrix has odd determinant.

Indeed the first six rows on the even columns reduce to the identity.
Subtract from each extra row its partner in the same parity cell.
The even columns of these differences vanish modulo two. On the divided
odd columns the differences are the tangent derivatives of the cardinal
products modulo two, since the two roots differ by twice that direction
modulo four. Before deleting the pivot, the two rows on $(A,B,C)$ are
\[
 (1,1,0),\qquad (1,0,1).
\]
At $(0,2)$ the tangent moves along the row, meeting $A,B$. At $(1,0)$
it moves in both slots, meeting $A,C$. Removing any one column leaves
an invertible binary pair. This proves the claim.

Apply the divided matrix to the difference of two sample arrays, with
the two nonpivot odd differences doubled. The product vanishes modulo
$2^H$. Invertibility forces equality of the six even entries and equality
modulo $2^{H-1}$ of both remaining odd entries. Their two top bits are
independently invisible by the upper-bound argument, giving exactly four
arrays.
\end{proof}

\subsection*{Lower bound}
Nonprimitive queries may be replaced by primitive ones at the same or
lower cost by adding the known valuation of the extracted factors and
capping. A zero input needs no call. We can therefore assume primitive
queries throughout.

Answer zero (odd) on the first two distinct parity cells visited, including
any repetitions there. A correct strategy must eventually visit a second
cell since sample parities are independent. Any two distinct cells admit
at least two different completions to the displayed pattern. For two
in a row put the third in the unused column in either other row.
Transpose for a column. For two in distinct rows and columns add a
mark in the unused column in either occupied row.

Keep two such families, fixing the first visited sample to one in both.
The two initial answers leave both families intact.
The families have distinct profiles across them because their parity
patterns differ. They are translates of the \emph{same} subgroup, even
though their odd positions differ. This is why we kept the two invisible
bits in the array count.

Whenever the next cost varies in both surviving translates, choose the
minimum possible cost $d$ from Lemma~\ref{half}. It is the same in both,
halves each, and leaves a common translation subgroup by the last
sentence of the lemma. The strategy cannot finish while both families
survive. Thus some question must be constant on at least one family
at its current size. Choose that answer and keep that family alone.
This spends a third question without shrinking the chosen family.
Thereafter always keep at least half by the lemma.

The final leaf has at most four arrays from the chosen family by
Lemma~\ref{fibres}. Starting at $2^{8(H-1)}$ requires at least
$8(H-1)-2$ shrinking calls along this history in addition to the three
free of shrinkage. Their sum is $8H-7$, proving Theorem~\ref{adaptive}.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/learning.pdf}
\caption{Fix the first sample to one. The other eight in row order each contribute one bit ($1,3$ for odd, $2,6$ for even, ignoring invisible top bits). The first four bits index columns and the last four index rows, least significant first.}
\label{fig:learning}
\end{figure}

\subsection*{Example and limits}
For $H=3$ the companion strategy uses all 17 calls on sample values
\[
 \begin{pmatrix}1&3&2\\2&2&1\\6&2&6\end{pmatrix}.
\]
It asks nine sample questions and then eight questions with answer two.
In Figure~\ref{fig:learning} the first nine answers already determine
24 of 36 readings. The \href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/blob/main/notes/ternary-growth/figures/learning.html}{offline replay}
shows which further readings are forced at each step.
On an all-odd sample array it stops after nine. The adversary proof,
rather than this example for one strategy, supplies the universal lower
bound. Neither bound prices the computation needed to find the next
question. A grid scan can be exponential in precision even though the
number of calls is linear. An efficient search for separating inputs is
the next algorithmic question.

\section{An exponential separation}
\begin{theorem}
If $F(H)$ denotes the minimum size of a fixed separating list, then
\[
 36\cdot2^{H-3}\le F(H)\le 9\cdot4^{H-2}\qquad(H\ge3).
\]
\end{theorem}
\begin{proof}
Reuse the isolating $Q$ of Section 2 and compare it with
$Q+2^{H-2}x^2yz$. For even $x$ or both $y,z$ even the perturbation
vanishes modulo $2^H$. For odd $x,z$ both outputs are odd. Thus separation
requires $x,y$ odd and $z=2\bmod4$. Here the perturbation has valuation
$H-1$, so the costs differ precisely if $2^{H-1}$ divides $Q$.
This forces $t=0\bmod4$ as before.

In this cell put $u=t/x$, $v=z/y$ modulo $L=2^{H-1}$. The condition is
\[
 f_v(u)=u(1+v)+(1+u+u^2)v^2=0\bmod L .
\]
For each $v=2\bmod4$ there is exactly one such $u$ modulo $L$.
Indeed $f_v(u)-f_v(w)$ equals $(u-w)$ times the odd factor
$1+v+(1+u+w)v^2$, so $f_v$ is a permutation. Its root is zero
modulo four.

Precompose both forms by $t\mapsto t+4jx$ for $0\le j<L/4$.
For a fixed $v$ the separating sets pick out different slopes $u$,
one per shift. The $L/4$ sets are nonempty, pairwise disjoint and
remain inside the original cell. Transport the entire collection to
each of the 36 cells by the unimodular maps of Section 2. A fixed
list must meet every set. The upper bound is Theorem~\ref{main}.
\end{proof}

\section{Three children out of four}

\begin{theorem}
At cap four the exact fixed minimum is $108$. More generally, for
$H\ge4$,
\[
 36\cdot2^{H-3}\le F(H)\le 27\cdot4^{H-3}.
\]
\end{theorem}
\begin{proof}
Use the projective charts of Section 1. Above each parent modulo
$2^{H-2}$ keep any three of its four children modulo $2^{H-1}$.
Two forms agreeing on this list agree everywhere at cap $H-1$ by
Theorem~\ref{main} (the chosen lifts are representatives at that
precision). In particular $Q'-Q=2R$ with $R$ integral by interpolation.

Put $m=2^{H-2}$. In one parent the children are offsets $m e$ in two
local coordinates, $e\in\F_2^2$. A child is active if $2m\mid Q$,
equivalently $2m\mid Q'$. At inactive children the costs already agree.
At active ones agreement is precisely $4m\mid 2R$. The active condition
is empty if $m\nmid Q$ at the parent. Otherwise it is an affine binary
equation in $e$, by Taylor expansion modulo $2m$.

If all four are active, the four values of $2R$ have zero alternating
sum modulo $4m$ since the mixed difference is divisible by $2m^2$.
Three agreements force the fourth. If exactly two are active, the
gradient of $Q$ modulo two is nonzero. The two children differ along
its binary tangent $w$. We show that $D_wR$ is even throughout this
parity class. Start at an active child $P$. Both $P$ and $P+2w$ are
roots of $Q$ modulo four. Agreement at cap three, available since
$H\ge4$, implies that $2R$ vanishes modulo eight at both points.
Subtracting gives $4D_wR(P)=0\bmod8$. Thus the two active values
of $2R$ agree modulo $4m$ by Taylor expansion, since the displacement
is $m$ times a vector reducing to $w$. At least one active child
was queried. This proves sufficiency on the whole grid and hence
on all inputs.

For necessity at cap four we isolate every pair among the four
children of a parent. The shifted witness of the preceding section
at $H=4$ isolates an axis-parallel pair. Indeed $v=2,6\bmod8$
gives the same root $u=4\bmod8$ since $v^2=4$ and $u$ is divisible
by four. Swapping slots gives the other axis. For a diagonal use
\[
 B=x^2yz+t^2z^2+xty^2-2xtyz,\qquad B'=B+2xtyz.
\]
On primitive inputs $B$ is even only at parity cells $00,10,01$
in the indexing of Section 4, by direct substitution. In each of
these cells two coordinates are even. Separation requires both
to be two modulo four, since otherwise the perturbation vanishes
modulo sixteen. In cells $10,01$ the value is two modulo four
after odd normalization. In cell $00$ write $x=y=1$ by normalization,
$t=2+4i,z=2+4j$. Then $B=4+4(i+j)\bmod8$ and the perturbation is
eight modulo sixteen. Exactly the two children with $i+j$ odd
separate. For a nonprimitive input the perturbation vanishes modulo
sixteen unless the extracted common factors have total valuation
one and all four residual coordinates are odd. In that case $B$
has valuation two and the perturbation valuation three.

Shears by four interchange the two lifts in either slot. Transport
to any other parent by swaps and shears, as in Section 2. These
maps biject children. Thus any two omitted children in one parent
leave a witness pair indistinguishable, proving $F(4)\ge36\cdot3$.
\end{proof}

\begin{figure}[!htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/corners.pdf}
\caption{The diagonal witness in the parent $t=z=2\bmod 4$ with $x=y=1$. The diagonal residues differ but their capped valuations agree. Omitting both off-diagonal probes hides the change.}
\label{fig:corners}
\end{figure}

\section{When geometry gives an exact learning cost}

\begin{theorem}[Equal fibres at two]
Let the possible coefficient arrays form a translate of a finite subgroup
over $\Z/2^H\Z$. Allow any fixed collection of linear evaluations followed
by capped valuation. If each full answer profile is shared by exactly
$B$ arrays out of $N$, its optimal adaptive depth is $\log_2(N/B)$.
The same conclusion holds for a property if two arrays agree on the
property exactly when they have the same profile.
\end{theorem}
\begin{proof}
Every history leaves a translate containing whole profile classes.
While at least two classes remain, an informative question exists.
By Lemma~\ref{half} it at least halves the population, and an adversary
can retain exactly half. A leaf has precisely $B$ arrays. Each class
itself is a translate by intersection of the answer congruences, so
the ratio is a power of two.
\end{proof}

For a known hard pattern with a normalized pivot, Lemma~\ref{fibres}
therefore gives depth $8(H-1)-2$. At cap three it costs 14 calls
instead of 17. The three calls saved are exactly the excess paid by
the unrestricted strategy. One can omit the three known odd samples
in the root algorithm below.

Consider a promised family of integral polynomial readouts
\[
 Q_{a,b}(X)=Q_0(X)+p\sum_{i=1}^r a_i U_i(X)
                       +p\sum_{j=1}^s b_j V_j(X)
\]
at prime $p$ and cap $H\ge2$. The parameters range independently
modulo $p^{H-1}$. The property to learn is $a$. The nuisance parameters
$b$ are unknown. A question returns one capped valuation at an allowed
integral input. All stated costs are worst-case deterministic depths.

\begin{lemma}[Cost of independent parameters]\label{cover}
Any successful strategy needs at least $(p-1)r(H-1)$ calls.
\end{lemma}
\begin{proof}
Fix $b$ and work on the additive group
$G=(\Z/p^{H-1}\Z)^r$. Always answer with the lowest cost $d$ among
the remaining candidates. If $d<H$, the eliminated candidates are
exactly the remaining points in the set $Q_{a,b}(X)=0\bmod p^{d+1}$.
On the original group this is empty or one coset by affinity. If
$d=H$ nothing is removed. On termination only one point remains.
The recorded cosets cover every other point and miss the survivor.
Add its singleton as an irredundant member of the cover. The coset
cover theorem of Lettl and Sun \cite{lettl} with multiplicity one
requires at least $1+(p-1)\log_p |G|$ members. Removing the singleton
gives the bound. The argument does not assume uniform posterior sets
at odd primes.
\end{proof}

\begin{theorem}[Smooth probes]\label{smooth}
Suppose there are $r$ allowed integral polynomial paths $X_k(T)$,
all integer parameters allowed, with the following properties.
\begin{enumerate}
\item $Q_0(X_k(0))=0\bmod p$ and the derivative of $Q_0(X_k(T))$
at zero is a unit modulo $p$.
\item Each $V_j$ vanishes identically on these paths.
\item The matrix $(U_i(X_k(0)))_{k,i}$ is invertible modulo $p$.
\end{enumerate}
Then the exact cost of the property is $(p-1)r(H-1)$.
With no nuisance and all inputs allowed this is also the cost of
learning the entire profile.
\end{theorem}
\begin{proof}
Start each path at $T=0$ modulo $p$. Given a root $T$ modulo $p^n$,
test $T+jp^n$ for $j=0,\ldots,p-2$ until the reading exceeds $n$.
Taylor expansion modulo $p^{n+1}$ gives a nonconstant affine function
of $j$ for the next digit after division by $p^n$. Exactly one choice
lifts, so if all tests fail take $j=p-1$ without a call. Iterating gives
$r$ roots at cap $H$. At these roots solve the linear system for $a$
after dividing by $p$. Its matrix reduces to the same invertible
matrix as at the starting points. Lemma~\ref{cover} proves optimality.
A full profile supplies every answer used in this recovery.
\end{proof}

The criterion asks for directions visible on smooth zeros and for paths
which suppress nuisance terms. Dimension alone cannot do this job.
For example let the only probes of $Q(u,v)=au+bv$ over $\F_2$ be the
two axes. Learning $a$ costs one question. Learning $a+b$ costs two,
although both properties have one bit. Allowing $(1,1)$ drops the
second cost to one.

\subsection*{Eight directions at every odd prime}
Take $Q_0=tz(ty+xz)$ and fix the coefficient of $t^2yz$ to one.
Allow the eight other monomial coefficients to vary in their prescribed
residue classes modulo $p$. For every odd prime use the following
starting points and vary the indicated coordinate additively.
\[
\begin{array}{c|c|c}
(x,t,y,z)&j&\text{coordinate}\\\hline
(1,0,j,1)&0,1,2&t\\
(j,1,1,0)&0,1&z\\
(j,1,-j,1)&0,1,2&y
\end{array}
\]
All eight derivatives are one. A variation vanishing at the first
three points is divisible by $t$ by quadratic interpolation. At $z=0$
the remaining factor is linear in the first slot times $y^2$, so the
next two points force divisibility by $z$ as well. After removing $tz$
the residual bilinear has no $ty$ term by the fixed coefficient.
On the last three points its values come from a polynomial in $j$
with coefficients given, up to sign, by the $xy,xz,tz$ terms.
They vanish by interpolation. This proves full rank. The exact
promised cost is therefore $8(p-1)(H-1)$, also a lower bound for
unrestricted profile learning. We do not have a matching unrestricted
odd-prime upper bound.

\subsection*{Finding questions without a grid scan}
For fixed prime and paths the smooth procedure takes linearly many
modular evaluations in $H$ and one fixed-size solve, with polynomial bit
complexity. The dyadic hard patterns of Section 4 admit a related shortcut.
After the nine samples the two root branches modulo four in each even
cell are known, since the even sample residue modulo four and the
derivative parity suffice. Select the eight branches in the fibre proof.
Lift each root one digit at a time along an odd partial derivative.
One call per root per level suffices by the binary version of the path
argument. The divided matrix of Section 4 now recovers the profile.
Thus on these patterns the $8H-7$ budget is achieved with no grid scan.
This does not resolve efficient selection for every singular pattern.
\section{Reproduction and scope}
From \texttt{companions/visual-proofs} in the accompanying repository,
run \texttt{python memory.py} for binary elimination and
\texttt{node count-memory.mjs} for enumeration of the $2^9$ perturbations
per table. Both use the reduction above. For a check independent of that
reduction, run in a fresh PowerShell 7 session
\begin{verbatim}
Add-Type -Path ./DirectProfiles.cs
[DirectProfiles]::Count()
\end{verbatim}
This splits the nine ordinary monomials into groups of four and five,
tabulates their partial values and visits all $8^4\cdot8^5$ sums.
Each profile is stored as two 36-bit integers by packing 18 two-bit
readings per integer. Exact pair equality handles hash collisions.
The resulting set has $2\,886\,742$ elements. This check still uses
the mathematical sufficiency of the 36 probes.

Lean checks one-slot interpolation, two lift lemmas at caps two and
three, the isolating pair on all $4^4$ representatives, and the weighted
histogram arithmetic in \texttt{ATG.Memory} and
\texttt{ATG.MemoryPapers}. The reductions, transport argument and
histogram generation remain outside Lean.

Run \texttt{python adaptive.py} to exercise the subgroup strategy at
caps two through six. It checks the computed representative against the
original profile on the full grid and replays the longest example at each
cap. The companion \texttt{ATG.Adaptive} checks selected arithmetic
steps of the coset argument, quadratic root lift, tangent test and
depth calculation. The script \texttt{replay-adaptive.mjs} uses the
Tensor Space evaluator to verify the 17 calls and count all 65,536
normalized arrays for the displayed mask with pivot $A$. It finds
16,384 profiles with four representatives each.
The full adaptive argument is given here. Formal coverage is detailed below. The minimum
fixed grid size above cap four remains open here.

Run \texttt{python learning.py} for the six child pairs and for
recovery at primes 3, 5, 7 and 11. The module \texttt{ATG.Learning}
checks selected congruences in the three-child and smooth proofs.
The geometric arguments and application of the cover theorem are
written proofs. The \href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/issues/35}{Claude review}
covers draft 1 and parts of draft 2. The second review confirmed
four arrays per profile in all 108 normalized families at cap three.
It did not check the fibre lemma at higher caps or the new results
of draft 3. No human review is recorded.

\subsection*{Review note on the adaptive lower bound}
The question is identification of a valuation profile, not recovery of the polynomial. Generalized binary search \cite{nowak} chooses binary tests to distinguish hypotheses. Projective orderings \cite{jp} control divisibility of homogeneous evaluations. Here tests have up to $H+1$ answers, and the halving argument uses a subgroup of sample arrays rather than a uniform distribution on profiles. Neither comparison establishes priority for the depth formula.

Here is a way to audit the passage from cap three to arbitrary caps in Lemma~\ref{fibres}. Keep the pivot as a formal zero difference. After subtracting the paired rows in the divided matrix, a binary kernel vector has $a+b=a+c=0$ in its three marked positions. One of $a,b,c$ is zero, so all three vanish. The first six rows then kill the other six components. For $H>0$ and an integral lift $A$ of this matrix, $2^H\mid Ax$ componentwise implies that $x=2y$ by the binary calculation. For $H>0$ this step reduces the problem to $2^{H-1}\mid Ay$. Iterate down to exponent zero. Thus the only freedom in the original array is in the high bit of each of two marked samples. This proof uses the binary calculation at every level, without assuming the branch choices repeat.

There is also a useful accounting invariant. With $N$ arrays in a surviving family and $t$ further probes along the adversary history, assign weight $2N$ while paired and $N$ after committing. Each step retains at least half the weight, including the transition between these regimes. A terminal weight is at most four. This yields $2\cdot2^{8(H-1)}\le4\cdot2^t$ after the first two calls.

The new Lean module \texttt{ATG.ReviewBounds} checks the binary pivot argument, kernel lifting, the four-element upper bound given the sample constraints, and the weight bound for the abstract histories. The complete proof below uses a direct alternative to the matrix argument. The independent script \texttt{notes/visibility/review\_checks.py} tests all $36\cdot3\cdot2^6$ pattern, pivot and branch choices modulo four. This finite check addresses the binary reduction only.

\subsection*{A second proof of the adaptive upper bound}
Here is an alternative argument that works also when the entire table is even. Fix $H\ge2$, put $M=2^{H-2}$ and work over $\mathbb Z/(4M)$. Ask the nine sample queries. Fix the top left entry to $2^d$, where $d$ is its reported cost. This includes zero at $d=H$. Multiplying all entries by one odd unit achieves the normalization and preserves every answer. Let $S$ contain all normalized tables with the given nine answers. It is closed under $X-Y+Z$ because each specified cost is a congruence.

Write $B=|\{MY:Y\in S\}|$. Every profile in $S$ has at least $B$ representatives. Indeed, for $X,Y\in S$ take
\[
                        X+M(Y-X).
\]
These tables belong to $S$ by repeated affine closure. For an arbitrary input let $x,y$ be the evaluations of $X,Y$. The cap-two theorem gives equal capped costs for $x,y$ because the nine readings agree at cap two. If $x$ is odd, then $y-x$ is even, so the modified evaluation is odd. If $x$ is even, then $x$ and $y$ agree modulo four, so $M(y-x)$ vanishes modulo $4M$. The map from $MY$ to the modified table is a translation and hence injective.

Conversely, one can recover $X$ from $MX$ and eight integers in $\{0,\ldots,M-1\}$. The first datum recovers every entry modulo four. For each nonpivot entry store its least nonnegative representative divided by four, rounded down. The pivot is fixed. Therefore $|S|\le BM^8$. Every nonempty history preserves the full profile classes it meets. A separating query cuts every branch to at most half by Lemma~\ref{half}. After at most $8(H-2)$ more calls the survivors must have just one profile. This argument does not require any nonzero sample at the pivot.

\subsection*{The adaptive theorem in Lean}
The formal proof uses the following alternative to the divided matrix.
Work modulo $2^H$, $H\ge2$. Orient the pattern so every column has
one mark. Let $X$ be a sample table and $D$ the difference from another
table in its profile and family. Every root of $X$ is a root of $D$.
We need only that implication and zero difference at the pivot.

First suppose $4D=0$. Write $C_j$ and $R_i$ for column and row sums.
In an even cell $(i,j)$, moving in the first slot by an even $t$ changes
the evaluation of any table $T$ by $t v$ with $v\equiv C_j(T)\pmod 2$.
Indeed the three cardinal derivatives are odd, and the other slot
selects column $j$ modulo two. For $T=D$ the change is exactly
$t C_j(D)$, since each coefficient error is a multiple of $2t$.
The transposed statement holds in the other slot.

At a point in this cell with value $x$ for $X$, take $t=-x$.
Since $C_j(X)$ is odd, the new value $x(1-v)$ gains at least one
power of two. Repeat until it vanishes. After the first move all
increments are divisible by four and leave the evaluation of $D$
unchanged. Thus at the starting point the value of $D$ was $x C_j(D)$.
At the sample itself this gives $D_{ij}=X_{ij} C_j(D)$, hence
$2D_{ij}=0$. Moving the second slot by two and subtracting gives
\[
  2R_i(D)=2R_i(X) C_j(D).
\]
In cells $(0,2)$ and $(1,0)$ these equations give
$2D_A+2D_B=0$ and $2D_C=2D_A$. The pivot forces all three doubled
differences to vanish. Now $2C_j(D)=0$ everywhere, so each even
entry of $D$ is zero.

For general $D$ induct on $n$ with $2^n D=0$, starting from the
trivial case $n=0$. Apply the preceding induction stage to $2D$,
which has the same root implication and zero pivot. This gives $4D=0$
and the argument above finishes the step. Taking $n=H$ gives the
required bound of four tables in a fibre.

\paragraph{Scope and reproduction.}
The declaration \texttt{ATG.ProbeGame.integer\_adaptive} states the
least worst-case depth for all integer coefficient arrays and all
integer questions, including zero inputs. At a leaf every compatible
array must give the same answer to every question. The proof transfers
both ways between these trees and residue trees by surjectivity of the
sample and query maps. It permits early stopping and repeated questions.
The modules \texttt{ProbeLift} and \texttt{ProbeFamilies} prove the
fibre bound and supply the two families after the first two questions.
The first answer is chosen before the second question is known.
\texttt{ProbeCover} supplies the upper bound and \texttt{ProbeGrid}
handles cap one. Run \texttt{lake build ATG.ProbeInteger} from the
\href{https://github.com/nemonesciat/Arithmetic-Tensor-Geometry/tree/main/lean}{Lean project}
with its pinned toolchain. The file prints the theorem's axioms.
This verification covers Theorem~\ref{adaptive}. The fixed-list
optima and profile counts have separate evidence.

\end{document}